\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[width=162mm,height=243mm,centering,headheight=14pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The hereditary approximation property and ultrapowers of Banach spaces},
 pdfauthor={Samir Hamad},pdfsubject={Functional analysis}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathcal F}
\newcommand{\U}{\mathcal U}
\newcommand{\E}{\mathcal E}
\newcommand{\Sg}{\mathcal S}
\newcommand{\pt}{\widehat\otimes_\pi}
\newcommand{\n}[1]{\left\lVert#1\right\rVert}
\newcommand{\ws}{w^*}

\newcommand{\step}[1]{\par\medskip\noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\cl}[1]{\overline{#1}^{\,\ws}}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\ann}{ann}
\DeclareMathOperator{\lin}{span}
\DeclareMathOperator{\dist}{dist}
\allowdisplaybreaks[2]
\title[Hereditary approximation and ultrapowers]{The hereditary approximation property and ultrapowers of Banach spaces}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{December 29, 2026}
\begin{document}
\begin{abstract}
We present a proof of the following assertion. If every closed subspace
of a Banach space $X$ has the approximation property, then the same
holds for every ultrapower of $X$. Equivalently, the hereditary
approximation property passes to spaces crudely finitely representable
in $X$. The argument uses a dichotomy for tensors of trace one
representing the zero operator. It treats the quotient by the constant
classes first, then transfers a tensor from an arbitrary subspace of
the ultrapower to a subspace of $X$. In the superreflexive case, for
each $\varepsilon>0$ the subspaces of $X$ admit common rank bounds
for uniform approximation with norm at most $1+\varepsilon$.
\end{abstract}
\maketitle

\section{Introduction}
All spaces are Banach spaces over a fixed field $\mathbb R$ or
$\mathbb C$, and subspaces are closed unless otherwise specified.
A space $X$ has the approximation property (AP) if for every compact
$K\subset X$ and every $\varepsilon>0$ there is a finite-rank
$A\in\mathcal L(X)$ with $\sup_{x\in K}\|Ax-x\|<\varepsilon$.
The hereditary approximation property (HAP) means that every subspace
has AP. Johnson and Szankowski \cite[Section 5, Question 4]{JS}
asked whether HAP is preserved under ultrapowers.

For an ultrafilter $\U$ on $I$ write
\[
 X_\U=\ell_\infty(I,X)/\{(x_i):\lim_\U\|x_i\|=0\}.
\]
We identify $X$ with the constant classes. The distortion of a linear
embedding $T$ is $\|T\|\|T^{-1}\|$, with inverse defined on its range.
\begin{thm}\label{main}
Suppose $X$ has HAP. Then $X_\U$ has HAP for every ultrafilter $\U$.
Equivalently, $Y$ has HAP whenever $Y$ is crudely finitely
representable in $X$, meaning that some $1\le C<\infty$ satisfies
\[
 \forall E\subset Y,\quad \dim E<\infty
 \ \Longrightarrow\ \exists\,T\in\mathcal L(E,X),\quad
      C^{-1}\|y\|\le\|Ty\|\le\|y\|\quad(y\in E).
\]
\end{thm}

Write $Y\prec X$ if a single $C$ works with $X$ replaced by
\emph{each} finite-codimensional subspace of $X$. Put
$R(Y)=Y^{**}/J_YY$, where $J_Y$ is the canonical embedding.
The proof separates two assertions.
\begin{thm}\label{tail}
If $X$ has HAP and $Y\prec X$, then $Y$ has HAP.
\end{thm}
\begin{thm}\label{mixed}
For $V=X_\U$ one has $V/X\prec X$. If $X$ has HAP and $V/X$
has AP, then $V$ has HAP.
\end{thm}
The difference between the two representability conditions matters
in the proof. In a finite-dimensional subspace of $X_\U$ the constant
directions may be prescribed in advance. Moving all of them to an
arbitrary subspace of finite codimension would require an additional
embedding argument. Passing first to the quotient avoids this step.
For $X$ with HAP the implications are
\[
  X_\U/X\prec X
   \ \xrightarrow{\ \text{Theorem~\ref{tail}}\ }\
   X_\U/X\text{ has HAP}
   \ \xrightarrow{\ \text{Theorem~\ref{mixed}}\ }\
   X_\U\text{ has HAP}.
\]
We prove Theorem~\ref{tail} by induction on the iterates of $R$.
Section~\ref{sec:height} shows why this induction terminates.
Proposition~\ref{alternative} gives two possible estimates on a tensor
witnessing failure of AP. In either case Proposition~\ref{graph}
transfers the failure to a subspace of $X$. The use of ordered
auxiliary coordinates is motivated by the graph construction in
\cite{Ham}. No assertion of that manuscript is used.

\subsection{Tensor conventions}
Let $B_U$ and $S_U$ denote the closed unit ball and unit sphere of $U$.
Write $U\pt W$ for the completed projective tensor product. A representation
$\sum_j u_j\otimes w_j$ has \emph{cost} $\sum_j\|u_j\|\|w_j\|$.
For an algebraic tensor, its norm is the infimum of costs of finite
representations. In the completion one takes absolutely summable
representations, obtained by approximating by finite tensors with
summable errors. We write $\pi_{U,W}$ for the norm of $U^*\pt W$. For
$u=\sum_i f_i\otimes y_i\in Y^*\pt Y$, with
$\sum_i\|f_i\|\|y_i\|<\infty$, put
\[
 \widehat u x=\sum_i f_i(x)y_i,\qquad
 u(B)=\sum_i(By_i)(f_i),
 \qquad \tr u=u(J_Y).
\]
Here $B\in\E=\mathcal L(Y,Y^{**})=(Y^*\pt Y)^*$. We use Grothendieck's tensor criterion
\cite{G}. The space $Y$ has AP if and only if
$\F(Y)=\{u:\widehat u=0\}$ is zero, equivalently if every element
of $\F(Y)$ has trace zero. If either factor has AP, the canonical
map $A\pt B\to\mathcal L(A^*,B)$ is injective.
For $A=Y^*$ it suffices to test on $Y\subset Y^{**}$.
Indeed, for $b^*\in B^*$ the scalar evaluation of the operator
defined by $\sum_j f_j\otimes b_j$ at $y^{**}$ is
$y^{**}(\sum_j b^*(b_j) f_j)$. The series inside the parentheses
converges in $Y^*$ and vanishes if all evaluations on $Y$ vanish.
If AP fails, restrict every first factor of a trace-one witness to
the separable closed span of its outputs. The resulting tensor still
has trace one and represents zero.

We use the principle of local reflexivity in the following form.
Given finite-dimensional $D\subset Y^{**}$, $G\subset Y^*$ and
$\eta>0$, there is $B:D\to Y$ satisfying
\[
 (1+\eta)^{-1}\|u\|\le\|Bu\|\le(1+\eta)\|u\|,\qquad
 f(Bu)=u(f)\quad (u\in D,\ f\in G),
\]
with $B(J_Yy)=y$ whenever $J_Yy\in D$. We identify $Y$ with $J_Y(Y)\subset Y^{**}$.

\section{Iteration of the bidual quotient}\label{sec:height}
We use the fact that HAP implies Rademacher type $p>1$
\cite[p.~1988]{JS}. Thus for independent random signs,
\[
  \big(\mathbb E\|\textstyle\sum_i\epsilon_i x_i\|^p\big)^{1/p}
      \le C_p\big(\textstyle\sum_i\|x_i\|^p\big)^{1/p}.
\]
Local reflexivity preserves this inequality in every even dual.

\begin{lem}\label{height}
If $Z$ has type $p>1$ with constant $C_p$ and $R^n(Z)\ne0$ for
$n\ge2$, then $(n-1)/4\le C_p(n-1)^{1/p}$. In particular $R^n(Z)=0$
for all sufficiently large $n$.
\end{lem}
\begin{proof}
Write $Z_j=Z^{(2j)}$ and let $q_D:D^{**}\to R(D)$ denote the
quotient map. The maps
\[
 Q_0=\id_Z,\qquad Q_j=q_{R^{j-1}(Z)}Q_{j-1}^{**}:Z_j\to R^j(Z)
\]
are metric quotients, since the adjoint of a metric quotient is an
isometry and Hahn--Banach makes its bidual a metric quotient again.
By naturality, $Q_jJ_{Z_{j-1}}=q_{R^{j-1}(Z)}J_{R^{j-1}(Z)}Q_{j-1}=0$.
Taking successive biduals and composing with the next quotient yields
\begin{equation}\label{kill}
 Q_n (J_{Z_{i-1}})^{(2(n-i))}=0\qquad (1\le i\le n).
\end{equation}
Choose a norm-one functional on $R^n(Z)$ and pull it back by $Q_n$
to $f\in S_{Z_n^*}$. Choose $x\in B_{Z_n}$ with $f(x)>1/2$ real.
We construct $x_i\in B_{Z_{2n-1}}$ for $2\le i\le n$, and for each
$D\subset\{2,\ldots,n\}$ a functional $f_D\in B_{Z_{2n-1}^*}$
satisfying $f_D(x_i)=\mathbf1_D(i)f(x)$.

For each $2\le j\le n$, $U=Z_{j-1}$ is a dual space. Let
$P:U^{**}\to U$ be its canonical contraction onto $U$. Write
\[
 A=J_{U^{**}},\quad B=J_U^{**},\quad
 L=(J_{U^*})^*,\quad N=P^{**}.
\]
Here $A,B:U^{**}\to U^{****}$ and $L,N$ act in reverse.
We have
\[
 LA=LB=NB=\id_{U^{**}},\qquad NA=J_UP.
\]
Indeed $LA=\id$ is the canonical retraction identity,
$LB=(J_U^*J_{U^*})^*$, $NB=(PJ_U)^{**}$, and $NA=J_UP$
by naturality. For every $H\in\mathcal L(U)$,
$H^{****}B=BH^{**}$, so
\begin{equation}\label{propagate}
 LH^{****}B=NH^{****}B=H^{**}.
\end{equation}
Fix $i\in\{2,\ldots,n\}$ and $D\subset\{2,\ldots,n\}$. Starting with
$T_1=S_1=\id_{Z_1}$, define
\[
 T_j=T_{j-1}^{****}\begin{cases}A&j=i,\\ B&j\ne i,\end{cases}
 \qquad S_j=\begin{cases}L&j\in D,\\ N&j\notin D\end{cases}
                 S_{j-1}^{****}.
\]
These are contractions $Z_j\to Z_{2j-1}$ and $Z_{2j-1}\to Z_j$,
respectively. Write $H_j=S_jT_j$. For $j\ne i$, $j\ge2$,
\eqref{propagate} gives $H_j=H_{j-1}^{**}$. Thus $H_{i-1}=\id$,
and $H_i$ is $\id$ or $J_{Z_{i-1}}P$ according as $i\in D$ or
$i\notin D$. In the second case $Q_n H_n=0$ by \eqref{kill}.
Since $T_n$ depends only on $i$ and $S_n$ only on $D$, the vectors
$x_i=T_nx$ and functionals $f_D=fS_n$ have the desired evaluations.
Taking $D$ to be the larger sign class gives
$\|\sum_{i=2}^n\epsilon_i x_i\|\ge(n-1)/4$. Taking the $p$th mean and applying the type inequality in
$Z_{2n-1}$ gives the claimed bound.
\end{proof}

\begin{lem}\label{local}
If $W\subset Z$, then $R(W)$ embeds in $R(Z)$ with distortion at
most two. Moreover $R(Z)\prec Z$.
\end{lem}
\begin{proof}
For $u\in W^{\perp\perp}$ and $z\in Z$,
$\dist(z,W)\le\|z-u\|$ by testing on $W^\perp$. Hence
$\dist(u,W)\le2\dist(u,Z)$.
Let $F\subset R(Z)$ be finite dimensional, $M\subset Z$ of finite
codimension, and $s:F\to Z^{**}$ a linear section. A finite cover of
the unit sphere gives a finite-dimensional $E\subset Z$ with
$\dist(su,E)\le2\|u\|$, since $\dist(su,Z)=\|u\|$. Choose by local
reflexivity $B:E+sF\to Z$ of norm at most two fixing $E$ and
preserving $M^\perp$. Then $(s-Bs)F\subset M^{\perp\perp}$ and
$\|u\|\le\|su-Bsu\|\le3\dist(su,E)\le6\|u\|$.
Since $M^{\perp\perp}$ is the canonical image of $M^{**}$ in
$Z^{**}$, local reflexivity in $M$ maps this finite-dimensional
range into $M$ with distortion at most two. The resulting distortion
is at most twelve, independently of $F$ and $M$.
\end{proof}

\section{An alternative for trace-one tensors}
For $B\in\E$ write $B_\flat=B^*J_{Y^*}$, $B^\sharp=(B_\flat)^*$,
and
\[
 q(B)=\inf_{\operatorname{codim}K<\infty}\|B|_K\|.
\]
We write $Bu$ for action on the output factor and $uB$ for
application of $B_\flat$ to the first factor.

\begin{prop}\label{alternative}
Let $Y$ be separable of type $p>1$. Suppose $R(Y)$ has HAP and
$\F=\F(Y)\ne\{0\}$. Some $t\in\F$ with $\tr t=1$ satisfies at least one
of the following conditions.
\begin{enumerate}
\item[(A)] $|t(B)|\le Cq(B)$ for all $B\in\E$ and some $C<\infty$.
\item[(B)] For every $\eta>0$ there are finitely many $u_i\in\F$,
$B_i\in\E$ such that
\[
 \n{t-\sum_i u_iB_i}_\pi+
       \sum_i\sqrt{\|u_i\|_\pi\|B_it\|_{Y^*\pt Y^{**}}}<\eta.
\]
\end{enumerate}
\end{prop}
The proof is by contradiction. Failure of (B) determines the ideal
structure of an algebra acting on $\F$. Failure of (A) supplies operators
small on subspaces of finite codimension. We combine the two facts
to construct compact two-sided multiplications. We will show that
on a nonzero invariant subspace of the predual their preadjoints act
transitively, although every finite sum of these operators has
spectral radius zero.

\subsection{The quotient algebra}\label{algebra}
For $S\in\E$, $S^\sharp$ is the unique weak star continuous
extension of $S$ to $Y^{**}$, and
$\|S^\sharp\|=\|S_\flat\|=\|S\|$. Use the product
$S\star B=S^\sharp B$ on $\E$. The identity
$(S\star B)_\flat=B_\flat S_\flat$ gives associativity, and $J_Y$
is the unit. Below we write $SB=S\star B$ for elements of $\E$.

For $u=\sum f_j\otimes y_j\in\F$ and $S\in\E$, the operator of
$uS=\sum S_\flat f_j\otimes y_j$, viewed in $Y^{**}$, equals
$\widehat u^{**}S=0$. Hence $uS\in\F$.
The tensor $Su=\sum f_j\otimes Sy_j$ initially has output in $Y^{**}$.
Its image in $Y^*\pt R(Y)$ represents zero and therefore vanishes,
by AP of $R(Y)$. To identify the kernel of this quotient map, recall
that if $q:D\to D/L$ is a quotient, then
\begin{equation}\label{right}
 \ker(\id_A\otimes q:A\pt D\to A\pt(D/L))
           =\overline{A\otimes L}^{\,A\pt D}.
\end{equation}
Indeed, every bounded bilinear form on $A\times D$ vanishing on
$A\times L$ factors through $A\times(D/L)$, so the two sides have
the same annihilator. Here the natural map $Y^*\pt Y\to Y^*\pt Y^{**}$
is isometric, since each $B\in\E$ extends by $B^\sharp$ without
increase of norm. Its range is closed. Thus $Su$ belongs to this
range and, on identifying the range with $Y^*\pt Y$, belongs to $\F$.
We have
\[
 (Su)(B)=u(BS),\quad (uS)(B)=u(SB).
\]
The first equality uses the extension $B^\sharp$. Thus $\F^\perp$
is a two-sided ideal, and it contains every finite-rank operator by
testing first on maps $y\mapsto f(y)z$ with $z\in Y^{**}$, where $u(y\mapsto f(y)z)=z(\widehat u^*f)=0$. Both
module actions vanish for $S\in\F^\perp$ by the same equalities.
We obtain a unital Banach algebra and its predual
\[
 \A=\E/\F^\perp=\F^*,\qquad 1=[J_Y],\qquad
 (aub)(x)=u(bxa),\qquad \|aub\|_\pi\le\|a\|\|u\|_\pi\|b\|.
\]
The bound follows by taking infima over lifts. The displayed duality
makes multiplication separately $\sigma(\A,\F)$-continuous.
In particular $u(1)=\tr u$.

For any closed $K\subset Y$ weak star density gives
\begin{equation}\label{restrict}
       \|B^\sharp|_{K^{\perp\perp}}\|=\|B|_K\|.
\end{equation}
Hence $q$ is a submultiplicative seminorm. For sums intersect the
two test subspaces. For $SB$ intersect a test subspace for $B$
with $B^{-1}(K^{\perp\perp})$ for a test subspace $K$ for $S$.

We also need separability of $\F$. Let $V$ be the closed span in
$Y^*$ of a countable norming set for $Y$, obtained by taking norming
functionals for a dense sequence in $S_Y$. Write $U=Y^*/V$.
For $z\in V^\perp$ and $y\in Y$, $\|z-y\|\ge\|y\|$, whence
$\|z\|\le2\dist(z,Y)$. Thus $U^*=V^\perp$ embeds into $R(Y)$
and has AP by the hereditary assumption. Consequently $U$ has AP
by dual descent \cite{G}. For $u\in\F$ the image in $U\pt Y$
represents zero on $V^\perp$ by $\widehat u^{**}=0$. It must vanish.
Applying \eqref{right} after interchanging factors gives
\[
      \F\subset\overline{V\otimes Y}^{\,Y^*\pt Y}.
\]
Both $V$ and $Y$ are separable, so $\F$ is separable.
In particular $P=B_\A$ is weak star compact metrizable.

\subsection{Consequences of failure of both alternatives}
Assume that no trace-one tensor satisfies either condition. No
$0\ne v\in\F$ can satisfy $|v([B])|\le C_v q(B)$, since choosing
$v([R])=1$ would give (A) for $v[R]$ since
$q(RB)\le\|R\|q(B)$. Also for $t(1)=1$,
\begin{equation}\label{cost}
 \inf_{u_i\in\F,\ a_i\in\A}
 \left(\n{t-\sum_i u_i a_i}_\pi+
              \sum_i\sqrt{\|u_i\|_\pi\|a_i t\|_\pi}\right)>0
\end{equation}
over finite families, by the isometry above.

\begin{lem}\label{bool}
The weak star closed two-sided ideals of $\A$ form a complete
Boolean algebra $\B$ with intersection as meet, weak star closed
linear span as join and two-sided annihilator as complement.
\end{lem}
\begin{proof}
First $a\A a=0$ implies $a=0$. Otherwise choose $u\in\F$ with
$u(a)=1$ and let $t=ua$. Then $t(1)=1$ and $(at)(x)=u(axa)=0$.
Taking the single term $ua$ in \eqref{cost} gives a contradiction.

If $Ia=0$ and $b\in I$, then $(ab)\A(ab)=0$, since $b\A\subset I$.
Hence $ab=0$. Reversing the argument shows the two annihilators
agree. Their common value $I^c=\ann I$ is a weak star closed ideal
by separate continuity. We have $I\cap I^c=0$ since each $x$ in
the intersection satisfies $x\A x=0$. Moreover
\[
 \overline{\lin\{ua:u\in\F,\ a\in I\}}^{\|\cdot\|_\pi}
                      =(I^c)_\perp .
\]
Indeed, the annihilator of the span in $\A$ is $\{x:Ix=0\}$, by
$(ua)(x)=u(ax)$. Here the subscript $\perp$ denotes preannihilation
in $\F$.
If $I$ were proper with $I^c=0$, choose $t\in I_\perp$ with
$t(1)=1$. Since $at=0$ for $a\in I$, density contradicts
\eqref{cost}. The ideal $\cl{I+I^c}$ has annihilator $I^c\cap I^{cc}=0$.
By the preceding argument $\cl{I+I^c}=\A$. For $x\in I^{cc}$ one has $x(I+I^c)\subset I$,
so $x\in I$. Likewise $x\in I$ implies $x\in\cl{xI}$.
Applying this last observation to $I\cap J$ gives
\begin{equation}\label{prod}
 I\cap J=\cl{\lin\{ab:a\in I,\ b\in J\}}.
\end{equation}
Replacing $J$ by a join in \eqref{prod} proves distributivity by
separate continuity. Arbitrary meets and joins exist as asserted.
\end{proof}

\subsection{Compact two-sided multiplications}
We introduce a second kind of ideal, which only needs to be norm closed.
Set
\[
 \D=\{d:\exists R_n\in\E,\quad
      \|[R_n]-d\|+q(R_n)\to0\}\subset\A.
\]
Submultiplicativity of $q$ and multiplication by a fixed representative
give two-sided ideal stability, and a diagonal choice gives norm closedness.
For $d\in\D$, $v\in\F$ and bounded $x_k\to0$ weak star in $\A$,
\begin{equation}\label{module}
                  \|dx_kv\|_\pi\to0 .
\end{equation}
Indeed, on a subsequence contradicting this assertion choose bounded
representatives in $\E$. Pass to a weak star convergent subnet and
subtract its limit in $\F^\perp$. The resulting representatives
$T_\alpha$ have norm bounded by $M$ and $T_\alpha y\to0$ weak star.
For finite-codimensional $K$,
\[
 \dist(T_\alpha y,K^{\perp\perp})
 =\|(T_\alpha y)|_{K^\perp}\|\longrightarrow0
\]
since $K^\perp$ is finite dimensional. Approximate $T_\alpha y$ in
$K^{\perp\perp}$ with error tending to zero. Equation~\eqref{restrict}
then gives $\limsup_\alpha\|B^\sharp T_\alpha y\|\le M\|B|_K\|\|y\|$.
Take the infimum over $K$.
Truncating an absolutely summable representation
$v=\sum f_j\otimes y_j$ at fixed $B$ gives
\[
 \limsup_\alpha\|dx_{k(\alpha)}v\|_\pi
 \le M\|d-[B]\|\|v\|_\pi+Mq(B)\sum_j\|f_j\|\|y_j\|.
\]
Taking $[B]\to d$, $q(B)\to0$ gives the contradiction.

For every $s\in\F$, $\varepsilon>0$ there is $C\in\E$ with
\begin{equation}\label{small}
       q(C)<\varepsilon,\qquad\|(1-[C])s\|_\pi<\varepsilon .
\end{equation}
Indeed let $j_q$ map $\E$ into the completion of $\E/\ker q$.
Separation of $(s,0)$ from the closed linear span of
$([C]s,j_q C)$ would give $a\in\A$ and a continuous functional
$\phi$ with $s(a)\ne0$ and $(sa)([C])=-\phi(j_q C)$ for all $C$,
contrary to failure of (A).

\begin{lem}\label{compact}
For each $d\in\D$, let $G_d$ consist of all $e\in\D$ such that
$S_{d,e}x=dxe$ sends every bounded weak star null sequence to a
norm null sequence. Then $G_d$ is weak star dense in $\A$.
\end{lem}
\begin{proof}
Fix $0\ne v\in\F$, choose $v(a)=1$, and put $s=av$.
Choose $C_j$ by \eqref{small} with $\varepsilon=2^{-3j}$,
$c_j=1-[C_j]$. Define, using finite sums throughout,
\[
 p_0(w)=\inf_{w=w_0+\sum u_jc_j}
       \left(\|w_0\|_\pi+\sum_j2^{-j}\|u_j\|_\pi\right),
       \qquad w_0,u_j\in\F .
\]
Combining repeated indices proves subadditivity. The representations
$w=w_0$ and $w=w[C_j]+wc_j$ give
\begin{equation}\label{seminorm}
 p_0(w)\le\|w\|_\pi,\qquad
 p_0(w)\le2^{-j}\|w\|_\pi+\|w[C_j]\|_\pi .
\end{equation}

\emph{Uniform approximation of convex combinations.}
For every $\eta>0$ there is $N=N(\eta)$ such that for any finite
convex combination $w=\sum\lambda_\ell w_\ell$ in $B_\F$ one can
choose indices, allowing repetitions, with
\begin{equation}\label{sample}
       p_0\left(w-N^{-1}\sum_{k=1}^N w_{\ell_k}\right)<\eta .
\end{equation}
Fix $j$ and choose $K$ of finite codimension with
$\|C_j|_K\|<2^{-3j}$. Put $H=K^\perp$. By Hahn--Banach
$\dist((C_j)_\flat f,H)\le2^{-3j}\|f\|$, with the distance attained
by subtracting a norm-preserving extension of the restriction to $K$.
Use representations of $w_\ell$ of cost at most two. Replacing the first
factors after multiplication by these approximants gives
$b_\ell\in H\pt Y$ with
\[
 \|b_\ell\|_{H\pt Y}\le M_j=2(\|C_j\|+2^{-3j}),\qquad
 \|w_\ell[C_j]-b_\ell\|_{Y^*\pt Y}\le2^{1-3j}.
\]
The second expression uses the natural contraction $H\pt Y\to Y^*\pt Y$.
The tensors $b_\ell$ need not lie in $\F$. Since $H$ is finite
dimensional, $H\pt Y$ is isomorphic to a finite sum of copies of $Y$
and has type $p$ with some constant $T_j$.
For independent samples $\xi_k$ of law $(\lambda_\ell)$, independent
copies $\xi'_k$ and random signs, symmetrization gives
\[
 \mathbb E\n{N^{-1}\sum b_{\xi_k}-\sum\lambda_\ell b_\ell}
 \le N^{-1}\mathbb E\n{\sum\epsilon_k(b_{\xi_k}-b_{\xi'_k})}
 \le2T_jM_j N^{1/p-1}.
\]
The first inequality is Jensen's inequality followed by invariance
of the independent differences under sign changes. The second uses
the type estimate conditional on the indices. For some sample the
norm is at most the last bound. Applying \eqref{seminorm} to the
difference in \eqref{sample}, whose projective norm is at most two,
and accounting for both replacements by the $b_\ell$, gives at most
$2^{1-j}+4\cdot2^{-3j}+2T_jM_jN^{1/p-1}$. Choose $j$ first, then $N$.

\emph{Simultaneous separation.}
Set $D_0=1+\|d\|$, $N_n=N(2^{-2n}/D_0)$,
$\delta_n=2^{-3n}/N_n$, and define
\[
 \mathcal P_n=\{dx:x\in P,\ \|dxs\|_\pi\le\delta_n\},
\]
\[
 p_1(w)=\inf_{w=w_0+\sum u_{n\ell}b_{n\ell}}
       \left(p_0(w_0)+\sum_{n,\ell}2^{-n}\|u_{n\ell}\|_\pi\right)
\]
with $b_{n\ell}\in\mathcal P_n$, $w_0,u_{n\ell}\in\F$.
Concatenating finite representations gives subadditivity. Thus
$p_1$ is a seminorm with $p_1\le p_0\le\|\cdot\|_\pi$.
We claim $p_1(s)>0$. Otherwise represent $s$ at cost less than $c>0$.
Put $m_n=\sum_\ell\|u_{n\ell}\|_\pi\le2^n c$, omitting zero terms.
Divide each group by $D_0m_n$ and apply \eqref{sample} with weights
$\|u_{n\ell}\|_\pi/m_n$ to
$u_{n\ell}b_{n\ell}/(D_0\|u_{n\ell}\|_\pi)$. Rescaling gives
$r_n=\sum_{k=1}^{N_n}v_{nk}a_{nk}$ with $a_{nk}\in\mathcal P_n$,
where, if the $k$th sampled index is $\ell$,
\[
 v_{nk}=\frac{m_n}{N_n}\frac{u_{n\ell}}{\|u_{n\ell}\|_\pi},
 \qquad a_{nk}=b_{n\ell}.
\]
Consequently
\[
 p_0\left(\sum_\ell u_{n\ell}b_{n\ell}-r_n\right)<2^{-2n}m_n,
\]
\[
 \sum_{n,k}\sqrt{\|v_{nk}\|_\pi\|a_{nk}s\|_\pi}
   \le\sum_n\sqrt{N_nm_n\delta_n}\le\sqrt c .
\]
Now $p_0(s-\sum r_n)\le p_0(w_0)+\sum_n2^{-2n}m_n<2c$. Write this remainder as
$r_0+\sum u_jc_j$ at cost below $2c$. Then
\[
 \sum_j\sqrt{\|u_j\|_\pi\|c_js\|_\pi}
 \le\sqrt{2c}\left(\sum_j2^j\|c_js\|_\pi\right)^{1/2}.
\]
By the choice of $C_j$,
$\sum_{j\ge1}2^j\|c_js\|_\pi\le\sum_{j\ge1}2^{-2j}<\infty$.
Letting $c\downarrow0$ contradicts \eqref{cost} for $t=s$.

Choose $h\in\A$ by Hahn--Banach with $s(h)\ne0$ and
$|w(h)|\le p_1(w)$. Testing $uc_j$ and $ub$, $b\in\mathcal P_n$,
gives $\|c_jh\|\le2^{-j}$ and $\|bh\|\le2^{-n}$.
Hence $[C_j]h\to h$ and $q(C_jH_0)\to0$ for any lift $H_0$ of $h$.
Thus $h\in\D$. By \eqref{module}, for $x_k\to0$ weak star in $P$
one has $dx_k\in\mathcal P_n$ eventually for each $n$.
It follows that $\|dx_kh\|\to0$.
By scaling this also holds for every bounded weak star null sequence.
Thus $h,ha\in G_d$ and $v(ha)=s(h)\ne0$. Since $G_d$ is linear
this proves the lemma.
\end{proof}

\subsection{An atom in the ideal lattice}
Let $\Sg=\{S_{d,e}:d\in\D,\ e\in G_d\}$. This family is closed
under composition since $S_{d,e}S_{b,c}=S_{db,ce}$ and the sequence
condition is preserved. Each $S\in\Sg$ is compact by metrizability
of $P$ and weak star to norm continuity there. In fact $S_{d,e}$ has preadjoint $u\mapsto eud$ on $\F$, which is
compact by Schauder's theorem. For $\psi\in\A^*=\F^{**}$, Goldstine's
theorem gives a bounded net in $\F$ converging weak star to $\psi$.
Its image under this preadjoint has a norm convergent subnet, necessarily
with limit $S^*\psi$ in the canonical copy of $\F$. This proves that
$S$ is weak star to weak continuous on all of $\A$.
For any weak star closed linear space $L\subset\A$,
\begin{equation}\label{detect}
  \Sg x\subset L\quad\Longrightarrow\quad \A x\A\subset L.
\end{equation}
First vary $e$ for each $d$ by Lemma~\ref{compact}, then vary $d$
using weak star density of $\D$ (take $d=0$ in the lemma).

\begin{lem}\label{atom}
The lattice $\B$ has an atom, i.e., a minimal nonzero ideal.
\end{lem}
\begin{proof}
\step{A compact topology with closed order}
Fix a compatible metric on $P$. Let $\mathcal H$ be the closure of
$\{I\cap P:I\in\B\}$ in the compact Hausdorff metric space of
nonempty closed subsets of $P$. For $C\in\mathcal H$ put
$\rho(C)=\cl{\lin C}$. If $I_n\cap P\to C$ and $y\in C$, choose
$y_n\in I_n\cap P$ converging weak star to $y$. For $a\in P$,
$ay,ya\in C$ by passing to limits. Thus $\rho(C)$ is an ideal,
and $\rho$ maps onto $\B$.

Write $N(z)=z/\max(1,\|z\|)$. We claim
\begin{equation}\label{haus}
       y\in\rho(C),\ S\in\Sg\quad\Longrightarrow\quad N(Sy)\in C.
\end{equation}
For $y\in\lin C$ lift the finitely many summands to get a bounded
sequence $y_n\in I_n$ converging weak star to $y$. Then
$Sy_n\to Sy$ in norm and $N(Sy_n)\in I_n\cap P$. For general $y$,
$Sy$ belongs to the weak closure, hence the norm closure, of
$S(\lin C)$ by weak star to weak continuity. This proves \eqref{haus}.

The relation $\rho(C)\subset\rho(E)$ is closed. Indeed if
$C_n\to C$, $E_n\to E$ and $\rho(C_n)\subset\rho(E_n)$, lift
$y\in C$ to $y_n\in C_n$. By \eqref{haus}, $N(Sy_n)\in E_n$,
so $N(Sy)\in E$ for each $S$. Use \eqref{detect}.
In particular the equivalence relation $\rho(C)=\rho(E)$ is
closed. The quotient topology under $\rho$ therefore makes $\B$ compact
Hausdorff with closed order. It is metrizable since complements
of images of complements of finite unions of basic open sets of
$\mathcal H$ form a countable base when the original base is countable.

\step{Continuity of intersection}
Suppose $I_n\to I$ and $J_n\to J$. Let $K$ be any cluster point
of $I_n\cap J_n$. Pass to a subsequence along which $I_n\cap J_n\to K$
and then to a further subsequence on which the three corresponding
unit balls have Hausdorff limits $C,E,H$. Then
$\rho(C)=I$, $\rho(E)=J$, $\rho(H)=K\subset I\cap J$.
Lift $y\in C,z\in E$ to their respective balls. For every $S\in\Sg$,
$(Sy_n)z_n\in I_n\cap J_n$ converges weak star to $(Sy)z$ by
norm convergence in the first factor. Dividing by a common bound
shows $(Sy)z\in K$. Apply \eqref{detect} to $\{a:az\in K\}$ to
obtain $yz\in K$. By separate continuity and \eqref{prod},
$K=I\cap J$, proving uniqueness of the cluster point.

\step{Continuity of complementation}
Use Boolean notation. For fixed $b$, $x\mapsto x\vee b$ is continuous
since $z\mapsto z\wedge b^c$ maps $[b,1]$ homeomorphically onto
$[0,b^c]$ and its inverse sends $x\wedge b^c$ to $x\vee b$.
To prove continuity of complementation let $\Phi(x)=[0,x^c]$.
Its graph is closed since $y\in\Phi(x)$ means $x\wedge y=0$.
Choose countably many closed balls $D_j$ whose interiors refine
every neighborhood with the ball contained in that neighborhood.
Then $P_j=\{x:\Phi(x)\cap D_j\ne\varnothing\}$ is closed.
By Baire the set $\B\setminus\bigcup_j\partial P_j$ is dense.
Fix $x$ in this set and let $x_n\to x$. If $x^c\in D_j$ then
$x\in P_j$, hence $x\in\operatorname{int}P_j$ and $\Phi(x_n)$
eventually meets $D_j$. Using arbitrarily small such balls yields
$y_n\le x_n^c$ with $y_n\to x^c$. Any limit point $z$ of $x_n^c$
satisfies $x^c\le z\le x^c$ by closed order and closed graph.

If $x_n\to0$, $x_n^c\to z\ne1$, then $x_n\vee b\to b$ but
$(x_n\vee b)^c\to z\wedge b^c$. At every continuity point $b$ we would have
$b^c=z\wedge b^c$, i.e., $z^c\le b$. This gives discontinuity throughout
the nonempty open set $\{b:z^c\not\le b\}$, a contradiction.
Now if $x_n\to x$ and $x_n^c\to z$, then $z\wedge x=0$ and
$x_n\wedge x^c\to0$ implies $x_n^c\vee x\to1$, so $z\vee x=1$.
This proves continuity everywhere, and join is continuous by duality.

\step{Extraction of an atom}
Under symmetric difference $\B$ is a nontrivial compact abelian
group. By separation of points by continuous characters choose a
nontrivial character $\chi$, necessarily with values in $\{1,-1\}$.
Then
\[
 J=\{x:\chi(x\wedge y)=1\text{ for every }y\in\B\}
\]
is a proper subgroup since $x\mapsto x\wedge y$ preserves symmetric
differences and the test $y=1$ excludes every $x$ with $\chi(x)=-1$.
If $a\le x\in J$, then $a\wedge y=x\wedge(a\wedge y)$, so $a\in J$.
Thus $J$ is a Boolean ideal, as $x\vee y=(x\mathbin{\triangle}y)
\mathbin{\triangle}(x\wedge y)$.
It is closed and open, since its complement is the projection of
the compact set where $\chi(x\wedge y)=-1$. Thus it has finite index.
The net of finite joins in $J$ has a cluster point $z\in J$, which
is its supremum by closed order. Hence $J=[0,z]$. Distinct elements
of $[0,z^c]$ lie in different cosets. This finite nonzero interval
has a minimal nonzero element.
\end{proof}

\subsection{The spectral contradiction}
\begin{proof}[Conclusion of the proof of Proposition~\ref{alternative}]
\step{Spectral radius of finite sums}
We first show that each $S\in\lin\Sg$ is quasinilpotent. Write
\[
 Sx=\sum_{i=1}^m d_i x e_i,\qquad d_i\in\D,\quad e_i\in G_{d_i},
\]
absorbing scalar coefficients into the left factors. Put
$C=\max_i\|e_i\|$ and choose $R_i$ with $q(R_i)<\varepsilon$,
$\|[R_i]-d_i\|<\varepsilon$. Then
$S_\varepsilon x=\sum_i[R_i]xe_i$ satisfies
$\|S_\varepsilon-S\|\le mC\varepsilon$.
Choose a common subspace $L$ of codimension $r$ with
$\|R_i|_L\|<\varepsilon$. For a word $W=R_{i_n}\cdots R_{i_1}$,
intersect $L$ with the inverse images of $L^{\perp\perp}$ under the
first $j$ factors acting from the right, $1\le j<n$.
The resulting $L_W$ has codimension at most $nr$, and
$\|W|_{L_W}\|\le\varepsilon^n$ by \eqref{restrict}.
Lifting an Auerbach basis of $Y/L_W$ by vectors of norm at most two
gives a projection $P_W$ with kernel $L_W$ and norm at most $2nr$.
Since $WP_W$ has finite rank,
\[
 \|[W]\|\le(1+2nr)\varepsilon^n,\qquad
 \|S_\varepsilon^n\|\le(1+2nr)(mC\varepsilon)^n.
\]
In the second estimate, each of the $m^n$ terms has left factor
$[W]$ and right factor a product of $n$ elements of norm at most $C$.
The codimension $r$ may depend on $\varepsilon$ but is fixed as
$n\to\infty$. Taking $n$th roots gives $r(S_\varepsilon)\le mC\varepsilon$. A nonzero spectral value
of the compact operator $S$ would be isolated. On a small circle
around it excluding zero and other spectral values from the disk,
the resolvents converge uniformly. The nonzero Riesz projection
would be the norm limit of zero projections, which is impossible.
For real spaces use complexification, which preserves compactness
and the spectral radius bounds obtained from powers.

\step{Restriction to an invariant subspace}
Take the atom $I$ from Lemma~\ref{atom} and put $M=(I^c)_\perp\ne0$.
Since $S(I^c)\subset I^c$ for each $S\in\Sg$, the preadjoints
preserve $M$ and their restrictions span an algebra
$\mathcal R$ of compact quasinilpotent operators. Indeed powers of
preadjoints have the same norms as the corresponding powers on $\A$,
and restriction cannot increase them. If $N\subset M$ is closed
and invariant, then for $x\in N^\perp$, $v\in N$ and $S\in\Sg$,
$v(Sx)=(S_*v)(x)=0$. Thus \eqref{detect} makes $N^\perp$ a weak
star closed ideal containing $I^c$. As $I$ is an atom, $I^c$ is
maximal among proper ideals in $\B$. Hence $N^\perp$ equals $\A$
or $I^c$, giving $N=0$ or $M$. For $0\ne v\in M$,
$\mathcal Rv\ne0$ by \eqref{detect} applied to $\ker v$.
The closure of $\mathcal Rv$ is invariant because $\mathcal R$ is
an algebra. It follows that $\overline{\mathcal Rv}=M$.

\step{Fixed point argument}
We use the argument of Lomonosov \cite{Lom}.
Choose $0\ne K\in\mathcal R$ and a closed ball $D\subset M$ of
positive radius centered outside $\ker K$ so small that
$0\notin D\cup H$, $H=\overline{K(D)}$. Cover the compact set $H$
by finitely many sets $\{y:T_jy\in\operatorname{int}D\}$ with
$T_j\in\mathcal R$ and take a subordinate partition of unity
$\varphi_j$. The continuous map
$x\mapsto\sum_j\varphi_j(Kx)T_jKx$ takes $D$ into itself and has
relatively compact image, since it factors continuously through
the compact set $H$. Schauder's theorem gives a fixed point
$x_0\ne0$. Then $\sum_j\varphi_j(Kx_0)T_jK\in\mathcal R$ has
eigenvalue one, a contradiction.
\end{proof}

\section{Transfer by finite-dimensional graphs}
\begin{lem}\label{lifts}
For $t\in\F(Y)$ and $K\subset Y$ of finite codimension there is
a unique $t_K\in Y^*\pt K$ mapping to $t$ under inclusion. These
lifts are compatible under inclusions $K'\subset K$. If $t$ satisfies
\textup{(A)}, then $\sup_K\|t_K\|_\pi\le C$ for the constant in \textup{(A)}.
\end{lem}
\begin{proof}
Choose a bounded projection $P_K:Y\to K$. Inclusion on tensors
has the left inverse $\id\otimes P_K$. The finite-rank map
$I-P_K$ sends $t$ to a tensor representing zero with finite-dimensional
output, hence to zero. Thus $t_K=(\id\otimes P_K)t$ works and
uniqueness gives compatibility. Under (A), using $A:K\to Y^{**}$
as a functional on $Y^*\pt K$, we obtain
\[
 |t_K(A)|=|t(AP_K)|\le Cq(AP_K)\le C\|A\|,
\]
because $AP_K$ agrees with $A$ on $K$.
\end{proof}

\begin{prop}\label{graph}
Suppose $Y\prec X$ with constant $C_0$ and $t\in\F(Y)$ has trace
one and satisfies (A) or (B) of Proposition~\ref{alternative}.
Then some subspace of $X$ fails AP.
\end{prop}
\begin{proof}
The construction places finite-dimensional graphs in $X$ and
produces a subspace $Z$ and tensors $\tau_n\in Z^*\otimes Z$ with
\begin{equation}\label{goal}
 \tr\tau_n\longrightarrow1,\qquad
 \|\widehat\tau_n\|\longrightarrow0,\qquad
 \sum_n\|\tau_n-\tau_{n+1}\|_\pi<\infty .
\end{equation}
For $b=\sum f_j\otimes y_j\in Y^*\otimes E$, $P:Z\to V\subset Y$,
$L:E\to Z$, use
\[
 [b;P,L]=\sum(f_jP)\otimes Ly_j,\qquad
 \|[b;P,L]\|_\pi\le\|P\|\|L\|\pi_{V,E}(b|_V).
\]
Every strict upper bound on the projective norm of an algebraic
tensor is realized in some finite-dimensional output subspace by
including the vectors of a finite representation of sufficiently
small cost. Finitely many such bounds can be realized simultaneously.
For $u\in\F(Y)$ the restriction $u|_V$ is zero as a tensor whenever
$V$ is finite dimensional.

\step{Step 1. Scalar parameters and finite tensors}
Under (A) start with $K_1=Y$ and use the bounded lifts of
Lemma~\ref{lifts}. Under (B) put $K_n=Y$ and $t_{K_n}=t$ for all $n$.
Set $a_n=2^{n^2}$, $H_n=1+a_n$, $\varepsilon_n=2^{-n}$, $L_0=1$.
After $L_{n-1}$ is known set
\[
 \delta_n=\frac{\varepsilon_n}{1+L_{n-1}+H_{n+1}} .
\]
In case (B) choose finite families $u_{ni}\in\F$, $R_{ni}\in\E$ with
\begin{equation}\label{fac}
 \n{t-\sum_i u_{ni}R_{ni}}_\pi<\delta_n,\qquad
 \sum_i\|u_{ni}\|_\pi<\delta_n,\qquad
 \sum_i\|R_{ni}t\|_\pi<\delta_n .
\end{equation}
Indeed use (B) with tolerance $\delta_n/2$, omit terms with $u=0$,
and replace each remaining pair $(u,R)$ by $(u/\lambda,\lambda R)$.
When $Rt\ne0$, take $\lambda=(\|u\|_\pi/\|Rt\|_\pi)^{1/2}$ so the
two individual costs both equal $\sqrt{\|u\|_\pi\|Rt\|_\pi}$.
For the remaining finitely many terms take $\lambda$ large enough
to keep their total first cost below $\delta_n/2$.
In case (A) use empty families throughout,
without imposing \eqref{fac}. Now set
\[
 L_n=2+a_n+a_{n+1}+\sum_i\|R_{ni}\|,\quad
 \eta_n=(1+\sum_i\|R_{ni}\|)^{-1}.
\]
After this recursion put $\delta_0=1$ and
\[
 U_n=1+L_n+H_{n+2},\qquad \gamma_n=\delta_{n-1}\delta_n\delta_{n+1}.
\]
Since $\delta_{n+1}U_n=\varepsilon_{n+1}$ and $0<\delta_j\le1$,
\begin{equation}\label{budget}
 \gamma_n\le\delta_{n+1},\qquad
 U_n\max(\gamma_n,\gamma_{n+1})\le\delta_n\varepsilon_{n+1}<\delta_n .
\end{equation}
Choose $b_n\in Y^*\otimes K_n$ with
$\pi_{Y,K_n}(b_n-t_{K_n})<\gamma_n$. In case (A) obtain $K_{n+1}$
by intersecting $K_n$ with the kernels of the first factors of
a representation of $b_n$. Thus $b_n|_{K_{n+1}}=0$ in (A). In both cases
\begin{equation}\label{bounds}
 \pi_{Y,K_n}(b_n-b_{n+1})<\gamma_n+\gamma_{n+1},\quad
 \pi_{V,K_n}(b_n|_V)<\gamma_n\quad(\dim V<\infty).
\end{equation}
Choose finite-dimensional $A_n\subset K_n$ realizing the first
bound and containing the output vectors of both tensors. Choose
$B_n\subset K_{n+1}$ finite dimensional, containing the output vectors
of $b_{n+1}$, with $\pi_{Y,B_n}(b_{n+1})<C_2$ for a fixed
$C_2>2+\sup_k\|t_{K_k}\|_\pi$.
In case (B) choose finite-dimensional $D_{ni}\subset Y^{**}$
containing $R_{ni}B_n$, $R_{ni}B_{n-1}$ (omit $B_0$), and the
images of the output vectors of $b_n,b_{n+1}$, so that
\begin{equation}\label{Rbound}
    \sum_i\pi_{Y,D_{ni}}(R_{ni}b_r)<2\delta_n\qquad(r=n,n+1).
\end{equation}
Indeed, for $r=n,n+1$ the sum of these norms with target $Y^{**}$
is less than $\delta_n+\gamma_r\sum_i\|R_{ni}\|<2\delta_n$ by
\eqref{fac} and \eqref{budget}. Take finite output spaces realizing
the strict inequalities and then enlarge them as specified.
All these choices precede the choice of the spaces $E_n,W_n$ below.

\step{Step 2. Finite output spaces for the next source}
For each $n$ we specify a finite-dimensional $D'_n\subset K_n$.
Under (A) set $D'_n=0$, since $b_n|_{K_{n+1}}=0$.
Under (B) put $k=n+1$. When evaluating first factors on $Y^{**}$ we
extend $f\in Y^*$ by $J_{Y^*}f$. This is contractive on projective
products. A tensor in $\F$ extended in this way represents zero on
$Y^{**}$ by bidualization. In particular $u_{ki}|_{D_{ki}}=0$ as
a tensor, because $D_{ki}$ is finite dimensional.

Choose algebraic $v_i\in Y^*\otimes Y$ approximating $u_{ki}$ so that
\[
 \sum_i(1+\|R_{ki}\|)\|u_{ki}-v_i\|_\pi<\eta_k\delta_k .
\]
Then \eqref{fac}, \eqref{budget} and the preceding restriction give
\begin{equation}\label{futuredata}
 \begin{aligned}
 \pi_{Y,Y}(b_n-\sum_i v_iR_{ki})&<3\delta_k,\\
 \sum_i\pi_{Y,Y}(v_i)&<2\delta_k,\qquad
 \sum_i\pi_{D_{ki},Y}(v_i|_{D_{ki}})<\eta_k\delta_k .
 \end{aligned}
\end{equation}
Here $v_iR_{ki}$ means applying $(R_{ki})_\flat$ to its first factor.
Include in $D'_n$ the output vectors of $b_n$ and all $v_i$,
and those of finite representations realizing the strict bounds
in \eqref{futuredata}. The three bounds then hold with output space
$D'_n$ in place of $Y$. This choice uses no information about
$E_{n+1}$ below.

\step{Step 3. Order of the dimension choices}
Start with $E_0=W_1=W_2=0$. At stage $n$ choose finite-dimensional
$E_n\subset K_n$ first and $W_{n+2}\subset K_n$ second. Both must
contain $A_n+B_n+D'_n$, and $E_n$ must also contain $B_{n-1}$ if
$n>1$. Impose
\begin{equation}\label{dimensions}
 \begin{array}{ll}
 \pi_{V,E_n}(b_n|_V)<\gamma_n & (V=E_{n-1},W_n,W_{n+1}),\\
 \pi_{V,W_{n+2}}(b_n|_V)<\gamma_n & (V=E_n,W_{n+1}).
 \end{array}
\end{equation}
Every source in each row has been fixed before its target.
Equation~\eqref{bounds} gives the required bounds in $K_n$.
Adding the output vectors of the finite representations gives
the stated subspaces.

\step{Step 4. Realization in $X$}
For finitely supported parameters $x_n\in E_n\subset K_n$,
$w_n\in W_n\subset Y$, $z_{ni}\in D_{ni}$, set $x_0=0$ and
\[
 p_n=x_{n-1}+x_n+w_n,\qquad h_{ni}=R_{ni}x_n+z_{ni}.
\]
Represent each of the following expressions in a separate block of $X$,
using its finite-dimensional range in $Y$ or $Y^{**}$.
\begin{equation}\label{blocks}
           x_n,\quad w_n,\quad a_np_n,\quad\eta_n z_{ni},\quad h_{ni}.
\end{equation}
Here and below the last two types are absent in case (A).
Enumerate the nonzero blocks in increasing order of $n$, with
any fixed order within each stage. The range of an $h_{ni}$ block
is contained in $R_{ni}E_n+D_{ni}\subset Y^{**}$.
By local reflexivity and $Y\prec X$ each block admits a contractive
embedding with inverse norm at most $2C_0$ into any prescribed
finite-codimensional subspace of $X$. After placing the first $j$
blocks choose a finite set of norm-one functionals norming their
sum within a factor two. Place all later blocks in the common
kernel of every set chosen so far. For an initial sum $u$ and a
later sum $v$ we have $\|u\|\le2\|u+v\|$. Thus the initial projections
have norm at most two and block projections at most four.
Let $Z$ be the closure of the sums in \eqref{blocks} with the stated
relations. Using the coordinate names for maps on $Z$ gives, for
$C_1=8C_0$,
\[
 \|x_n\|,\|w_n\|,\|h_{ni}\|\le C_1,\qquad
 \|p_n\|\le C_1/a_n,\qquad \|z_{ni}\|\le C_1/\eta_n .
\]
Write $X_n:E_n\to Z$, $V_n:W_n\to Z$, $J_{ni}:D_{ni}\to Z$ for the insertions of a single parameter
$x_n,w_n,z_{ni}$, respectively. By summing the affected coordinates,
\[
              \|X_n\|\le L_n,\quad\|V_n\|\le H_n,\quad\|J_{ni}\|\le2 .
\]

\step{Step 5. The term involving the next coordinate}
For $L=X_n,V_{n+2}$ we require
\begin{equation}\label{next}
       \|[b_n;x_{n+1},L]\|_\pi\le6C_1\varepsilon_{n+1} .
\end{equation}
In case (A) this term is zero. In case (B) write $k=n+1$.
Use the $v_i$ of Step 2. Their estimates \eqref{futuredata} hold
with the domain of $L$ as output space since it contains $D'_n$.
By $R_{ki}x_k=h_{ki}-z_{ki}$ we have
\[
 [b_n;x_k,L]=[b_n-\sum_i v_iR_{ki};x_k,L]
       +\sum_i[v_i;h_{ki},L]-\sum_i[v_i;z_{ki},L].
\]
For the middle term we only use the norm bound on $h_{ki}$,
with the first factors of $v_i$ extended to $Y^{**}$. For the last
term use the restriction to $D_{ki}$, where $z_{ki}$ takes its values.
The three terms together have norm at most
\[
 C_1\|L\|(3\delta_k+2\delta_k+\eta_k^{-1}\eta_k\delta_k)
 \le 6 C_1\varepsilon_{n+1},
\]
since $\|L\|\le\max(L_n,H_{n+2})\le U_n$. This proves \eqref{next}.

\step{Step 6. Summing the differences}
Put $\tau_n=[b_n;p_n,X_n]$. Then $p_nX_n=\id_{E_n}$, so
$\tr\tau_n=\tr b_n\to1$ and
$\|\widehat\tau_n\|\le C_1L_n\gamma_n/a_n\to0$.
Indeed, $\widehat\tau_n=X_n\widehat b_n p_n$ and
$\|\widehat b_n\|_{Y\to K_n}\le\gamma_n$ since $t_{K_n}$ represents
zero. To prove the last assertion of \eqref{goal}, split
\begin{equation}\label{splitgraph}
 \begin{aligned}
 \tau_n-\tau_{n+1}
  &=[b_n;p_n-p_{n+1},X_n]+[b_n-b_{n+1};p_{n+1},X_n]\\
  &\quad+[b_{n+1};p_{n+1},X_n-X_{n+1}].
 \end{aligned}
\end{equation}
In the third term the output space is $B_n\subset E_n\cap E_{n+1}$.
Changing $p_n$ to $p_{n+1}$ costs at most
$6C_1\varepsilon_{n+1}+3C_1L_n\gamma_n$ by \eqref{next}, the first row of \eqref{dimensions} and
$p_{n+1}-p_n=x_{n+1}-x_{n-1}+w_{n+1}-w_n$.
Changing $b_n$ to $b_{n+1}$ then costs at most
$C_1L_n(\gamma_n+\gamma_{n+1})$ by the choice of $A_n$.

For the remaining change of target define on $B_n$
\[
 Q_n=X_n-X_{n+1}+V_{n+2}
        -\sum_iJ_{ni}R_{ni}+\sum_iJ_{n+1,i}R_{n+1,i}.
\]
All compositions are defined since $B_n\subset W_{n+2}$ and
$R_{ki}B_n\subset D_{ki}$ for $k=n,n+1$. On input $y\in B_n$
the nonzero parameters are
\[
 (x_n,x_{n+1},w_{n+2})=(y,-y,y),\qquad
 z_{ni}=-R_{ni}y,\quad z_{n+1,i}=R_{n+1,i}y .
\]
Hence $p_{n+1}=p_{n+2}=0$, all $h$ coordinates vanish and $p_n=y$.
The unweighted parameters $x_n,x_{n+1},w_{n+2}$ cost at most $3\|y\|$.
The two families of weighted $z$ coordinates cost at most $2\|y\|$
because $\eta_k\sum_i\|R_{ki}\|\le1$. This gives $\|Q_n\|\le a_n+5$.
Therefore
\[
 \|[b_{n+1};p_{n+1},Q_n]\|_\pi\le C_1C_2(a_n+5)/a_{n+1}.
\]
The $J_{ki}R_{ki}$ terms together cost at most
$4C_1(\delta_n+\delta_{n+1})/a_{n+1}$ by \eqref{Rbound}.
In $[b_{n+1};p_{n+1},V_{n+2}]$ replace $b_{n+1}$ by $b_n$ at cost
$C_1H_{n+2}(\gamma_n+\gamma_{n+1})$. In $p_{n+1}=x_n+x_{n+1}+w_{n+1}$ the sources $x_n,w_{n+1}$
now cost at most $2C_1H_{n+2}\gamma_n$ together, and $x_{n+1}$
costs at most $6C_1\varepsilon_{n+1}$ by \eqref{next}.
Putting $g_n=\max(\gamma_n,\gamma_{n+1})$ and adding the bounds
in \eqref{splitgraph}, we obtain
\[
 \|\tau_n-\tau_{n+1}\|_\pi\le C_1\left(
 12\varepsilon_{n+1}+5U_n g_n+
 \frac{C_2(a_n+5)+4(\delta_n+\delta_{n+1})}{a_{n+1}}\right).
\]
Here $U_n g_n\le\varepsilon_{n+1}$ by \eqref{budget}, and
$a_n/a_{n+1}=2^{-2n-1}$. The right side is summable, proving \eqref{goal}.
Thus $\lim\tau_n\in Z^*\pt Z$ has trace one and represents zero.
\end{proof}

\section{Subspaces of an ultrapower}
Put $V=X_\U$, $T=V/X$, and let $Q:V\to T$ be the quotient map.
For $y=[(y_\alpha)]\in V$ define
\[
 P:V\to X^{**},\qquad (Py)(p)=\lim_\U p(y_\alpha)=:\widehat p(y)
                       \quad(p\in X^*).
\]
Then $\|P\|\le1$ and $P|_X=J_X$. We suppress canonical embeddings.
We will replace a section of $Q$ by a copy of its domain in $X$.
We need bounded extensions of individual functionals on that copy.
They must lie in a space whose dimension can be bounded \emph{before}
we decide which vectors they must annihilate.

\begin{lem}\label{placement}
Let $F\subset T$ and $\Phi\subset X^*$ be finite dimensional.
\begin{enumerate}
\item There is a linear $S:F\to V$ with
$QS=\id_F$, $\|S\|\le6$ and $\widehat p S=0$ for every $p\in\Phi$.
\item There is an integer $m=m(F)$ such that for every finite-dimensional
$M\subset X^{**}$ there are a linear $v:F\to X$ and a subspace
$C\subset X^*$ satisfying
\begin{gather}
 pv=0\ (p\in\Phi),\qquad
 \tfrac12\|u\|\le\|vu\|\le7\|u\|\quad(u\in F),\label{vbound}\\
 \dim C\le m,\qquad z(h)=0\quad(z\in M,\ h\in C),\label{cbound}\\
 \forall g\in F^*\quad\exists h\in C\quad
      hv=g,\qquad \|h\|\le24\|g\|.\label{netext}
\end{gather}
\end{enumerate}
\end{lem}
\begin{proof}
The zero-dimensional case is immediate. For any linear section $S_0:F\to V$, choose finite-dimensional $X_0\subset X$
with $\dist(S_0u,X_0)\le2\|u\|$ by the covering argument in
Lemma~\ref{local}. Take $B:X_0+PS_0F\to X$ of norm at most two
fixing $X_0$ and preserving $\Phi$ by local reflexivity.
Then $S=S_0-BPS_0$ has the required pairings and $\|Su\|\le3\dist(S_0u,X_0)$.

Fix a finite $1/2$-net $\{g_1,\ldots,g_m\}$ in $B_{F^*}$.
Now let $M$ be given. Enlarge $\Phi$ to $\Phi'$ by adjoining a finite set of unit
functionals norming $M$ within factor two. Form a new section $S'$
for $\Phi'$. Represent the images of a basis under $S'$ by bounded
families, giving maps $v_\alpha:F\to X$. By finite nets,
$\|v_\alpha u\|\to_\U\|S'u\|$ uniformly on the unit sphere.
Evaluation $e:X\to(\Phi')^*$ is onto, since its adjoint is injective
and the target is finite dimensional. Choose a bounded linear right
inverse $b$. Since $\widehat pS'=0$ for $p\in\Phi'$, finite dimensionality
gives $\lim_\U\|ev_\alpha\|=0$. Thus some $v=(I-be)v_\alpha$ satisfies
\eqref{vbound}, as $\|u\|\le\|S'u\|\le6\|u\|$.
For $z\in M$, $u\in F$, we have
\[
 \|z+vu\|\ge\tfrac12\|z\|,\qquad
 \tfrac12\|u\|\le\|vu\|\le3\|z+vu\|.
\]
Consequently $z+vu\mapsto g_j(u)$ is well defined on $N=M+vF$
and has norm at most six. Evaluation $X^*\to N^*$ is a metric
quotient, since its adjoint is the isometric inclusion of $N$
and $N$ is finite dimensional. Lift each of these $m$ functionals
to $h_j\in X^*$ of norm at most twelve and set $C=\lin\{h_j:1\le j\le m\}$.
For $g\in B_{F^*}$ choose successively net points so that
$g=\sum_{\ell\ge0}2^{-\ell}g_{j_\ell}$, by doubling the remainder
at each step. Then $h=\sum_{\ell\ge0}2^{-\ell}h_{j_\ell}\in C$
has norm at most $24$ and $hv=g$. Scaling proves \eqref{netext}.
\end{proof}

\begin{lem}\label{protect}
Let $K$ be a Banach space, $u\in W^*\pt K$, $m\ge0$ an integer and
$\pi_{W,K}(u)<a$. There is a finite-dimensional $D\subset K$ such
that for every $D\subset K'\subset K$ with $\dim(K/K')\le m$,
if $u$ lifts to $W^*\pt K'$, its unique lift has norm less than $a$.
\end{lem}
\begin{proof}
Choose an absolutely summable representation $u=\sum f_j\otimes y_j$
of cost less than $a$, then $N$ so large that
\[
 \sum_{j\le N}\|f_j\|\|y_j\|+
 (1+2m)\sum_{j>N}\|f_j\|\|y_j\|<a.
\]
Let $D=\lin\{y_1,\ldots,y_N\}$. By lifting an Auerbach basis of
$K/K'$ with norms at most two we obtain a projection onto $K'$ of
norm at most $1+2m$. Acting on the outputs, this projection recovers
any lift, fixes the first $N$ outputs and gives the asserted bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mixed}]
Let $M_0\subset X$ have finite codimension. With $\Phi=M_0^\perp$
Lemma~\ref{placement} gives $vF\subset M_0$, proving $T\prec X$ with distortion
at most $14$.
Suppose $X$ has HAP, $T$ has AP and $W\subset V$ fails AP. Choose
$\tau\in\F(W)$ of trace one. Then
\begin{equation}\label{Qt}
                   Q\tau=0\quad\text{in } W^*\pt T
\end{equation}
by AP of $T$, with $Q$ acting on outputs.
By Lemma~\ref{lifts}, $\tau$ lifts uniquely to $W^*\pt K$
for every finite-codimensional $K\subset W$. We keep the symbol
$\tau$ for these lifts. Their norms need not be uniformly bounded.

\medskip\noindent\emph{Step 1. Choosing the tensors before their placements.}
At stage $i$ we record specified first factors $\varphi\in W^*$
in a finite list $\mathcal H_i$. Choose once for each such functional
a norm-preserving extension $f_\varphi\in V^*$ and write
\[
 p_\varphi=f_\varphi|_X,\qquad
 f_\varphi=\widehat{p_\varphi}+q_\varphi Q,\qquad
 q_\varphi\in T^*,\quad\|q_\varphi\|\le2\|\varphi\|.
\]
This decomposition exists because the difference vanishes on $X$.
Initialize $K_0=K'_0=W$, $T_0=T$, $W_0=0$ and
$\mathcal H_0=\varnothing$. Stage $i$ ends by selecting
finite-codimensional spaces
$K_i\subset K'_i\subset K_{i-1}$, $T_i\subset T_{i-1}$
with $QK_i\subset T_i$. Set $e_i=2^{-i}$.
Choose $t_i\in W^*\otimes K_{i-1}$ of trace one with
$\pi_{W,K_{i-1}}(t_i-\tau)<e_i$ by approximation and normalization.
Record the first factors of a representation supported on
$\ran\widehat t_i$ in the second variable.

The invariant at the end of stage $i$ will be
\begin{equation}\label{invariant}
       \ran\widehat t_i\subset K'_i,\qquad
                    \pi_{W,K'_i}(t_i-\tau)<e_i .
\end{equation}
For $i>1$, the previous invariant and $K_{i-1}\subset K'_{i-1}$
give a representation of $t_{i-1}-t_i$ in $W^*\otimes K'_{i-1}$
of cost less than $e_{i-1}+e_i$. Record its first factors and
let $E_i\subset K'_{i-1}$ span its outputs and the ranges of
$\widehat t_{i-1},\widehat t_i$. Put $E_1=\ran\widehat t_1$.

Since $T_{i-1}$ is complemented in $T$, \eqref{Qt} also holds with
target $T_{i-1}$ when using the lift into $K_{i-1}$.
Represent $Qt_i$ in $W^*\otimes T_{i-1}$ at cost $<e_i$,
record its first factors and let $W_i$ span its outputs.
This completes $\mathcal H_i$.

\medskip\noindent\emph{Step 2. Preserving the estimate under the next restriction.}
Put $F_i=QE_i+W_{i-1}+W_i$. The integer $m(F_i)$ in
Lemma~\ref{placement} is now known. Apply Lemma~\ref{protect} to
\[
 K=K_{i-1},\qquad u=t_i-\tau,\qquad m=m(F_i),\qquad a=e_i
\]
to obtain $D_i\subset K_{i-1}$. Set $G_i=D_i+\ran\widehat t_i$.
No bound on $\dim G_i$ is needed.

Let $\Phi_i$ be spanned by the $p_\varphi$ from earlier lists and
the spaces $C_s$ already constructed for $s<i$. Choose the section
$S_i:F_i\to V$ by Lemma~\ref{placement} for $\Phi_i$. Then choose
$v_i:F_i\to X$ and $C_i\subset X^*$ by the same lemma for $\Phi_i$ and
\[
 M_i=PG_i+\sum_{s\le i}(PE_s+PS_sF_s)+\sum_{s<i}v_sF_s
                 \subset X^{**}.
\]
Define
\[
 \begin{aligned}
 K'_i&=K_{i-1}\cap\bigcap_{h\in C_i}\ker\widehat h,\\
 T_i&=T_{i-1}\cap\bigcap_{\varphi\in\mathcal H_i}\ker q_\varphi,\\
 K_i&=K'_i\cap Q^{-1}(T_i)\cap
                \bigcap_{\varphi\in\mathcal H_i}\ker\widehat{p_\varphi}.
 \end{aligned}
\]
Since $C_i$ annihilates $PG_i$, we have $G_i\subset K'_i$ and
$\dim(K_{i-1}/K'_i)\le m(F_i)$. Both $t_i$ and $\tau$ lift to
$K'_i$, so Lemma~\ref{protect} gives \eqref{invariant}. In particular
the estimate is required only in $K'_i$, before imposing the extra
conditions that define $K_i$.

\medskip\noindent\emph{Step 3. The subspace and its functionals.}
For $y\in E_r$ and $w\in W_r$ put
\[
 j_ry=(y-S_rQy)+v_rQy,\qquad
 z_rw=(S_{r+1}-S_r)w+(v_r-v_{r+1})w .
\]
The parenthesized differences involving sections lie in $\ker Q=X$.
Thus $\|j_r\|\le14$, $\|z_r\|\le26$. Let
$Z=\overline{\lin}\bigcup_{r\ge1}(j_r E_r\cup z_r W_r)\subset X$.
On $\ran\widehat t_r\subset E_r\cap E_{r+1}$,
$j_r-j_{r+1}=z_rQ$ since $Q\ran\widehat t_r\subset W_r$.
For $h\in C_s$,
\begin{equation}\label{ann}
 \widehat h|_{E_r}=0,\qquad \widehat h S_r=0\quad(\text{all }r),
 \qquad hv_r=0\quad(r\ne s).
\end{equation}
For $r\le s$ use $PE_r+PS_rF_r\subset M_s$ and, for $r<s$,
$v_rF_r\subset M_s$. For $r>s$ use $E_r\subset K'_s$
and $h\in\Phi_r$.

For $\varphi\in\mathcal H_i$ abbreviate $(f,p,q)=(f_\varphi,
p_\varphi,q_\varphi)$. For every $s\le i+1$ apply \eqref{netext}
to $g=fS_s-pv_s\in F_s^*$, obtaining
\[
 h_s\in C_s,\qquad h_sv_s=fS_s-pv_s,\qquad
 \|h_s\|\le24(6+7)\|\varphi\|=312\|\varphi\|.
\]
Set
\[
 \varphi^\sharp=\left.(p+\sum_{s\le i+1}h_s)\right|_Z,\qquad
 \|\varphi^\sharp\|\le L_i\|\varphi\|,\quad L_i=1+312(i+1).
\]
We claim
\begin{equation}\label{recover}
 \varphi^\sharp(j_ry)=\varphi(y),\qquad \varphi^\sharp(z_rw)=0 .
\end{equation}
Indeed, by \eqref{ann} each $h_s$ vanishes on $y-S_rQy$ and
$(S_{r+1}-S_r)w$. On $v_rF_r$ the corrected functional
$p+\sum_{s\le i+1}h_s$ takes the value $fS_r$ after composition with
$v_r$ for $r\le i+1$, and $pv_r=0$ for $r\ge i+2$ since $p\in\Phi_r$.
For $r\le i+1$ the first value is $p(y-S_rQy)+fS_rQy=f(y)$.
For $r\ge i+2$ one has $E_r\subset K_i$, so $\widehat p(y)=qQy=0$,
and $\widehat pS_r=pv_r=0$ since $p\in\Phi_r$.
For $r\le i$ the second value is
$p((S_{r+1}-S_r)w)+f((S_r-S_{r+1})w)=0$.
For $r=i+1$ only the correction at $i+1$ contributes, giving
$fS_{i+1}w=qw=0$ since $W_{i+1}\subset T_i$ and
$p\in\Phi_{i+1}\cap\Phi_{i+2}$. All terms vanish for $r\ge i+2$.

The choices in \eqref{netext} need not depend linearly on $g$.
Nevertheless, if $\sum_\ell a_\ell\varphi_\ell=0$ on $W$, then
$\sum_\ell a_\ell\varphi_\ell^\sharp$ vanishes on every generator of
$Z$ by \eqref{recover}, hence on $Z$. Thus $\Lambda\varphi=\varphi^\sharp$
defines a linear map on the algebraic span of the recorded functionals,
including repetitions. Only its bounds on individual lists will be used.

\medskip\noindent\emph{Step 4. Convergence in projective norm.}
Set $a_i=(\Lambda\otimes j_i)t_i$. Then $\tr a_i=1$ by
\eqref{recover}. Since $(j_i-j_{i+1})|_{\ran\widehat t_i}=z_iQ|_{\ran\widehat t_i}$,
we have the algebraic identity
\[
 a_i-a_{i+1}=(\Lambda\otimes j_{i+1})(t_i-t_{i+1})
                      +(\Lambda\otimes z_i)Qt_i .
\]
The two representations use lists $i+1$ and $i$ respectively.
In particular
\[
 \|a_i-a_{i+1}\|_\pi
 \le14L_{i+1}(e_i+e_{i+1})+26L_i e_i .
\]
The series of these bounds converges because $L_i=O(i)$ and $e_i=2^{-i}$.
Thus $a_i$ converges in $Z^*\pt Z$ to a tensor of trace one.
Yet $\widehat a_i z_rw=0$ and
$\|\widehat a_i j_ry\|=\|j_i\widehat t_i y\|\le14e_i\|y\|$
by \eqref{recover}. The limit operator vanishes on generators,
hence on $Z$. This contradicts HAP of $X$.
\end{proof}

\section{Proof of stability and consequences}
\begin{proof}[Proof of Theorem~\ref{tail}]
If $Y\prec X$ and $Z$ is crudely finitely representable in $Y$,
then $Z\prec X$ by composition. Lemma~\ref{local} therefore gives
$R^j(Y)\prec X$ for all $j\ge0$. The type inequality for $X$ passes
to $Y$ up to the distortion constant, so $R^n(Y)=0$ for some $n$
by Lemma~\ref{height}.

Proceed downwards. Suppose $Z=R^j(Y)$ and $R(Z)$ has HAP.
If $Z$ fails HAP, some separable $W\subset Z$ fails AP by the
trace criterion. Then $W\prec X$, $W$ has nontrivial type and
$R(W)$ has HAP by Lemma~\ref{local}. Proposition~\ref{alternative}
provides a trace-one tensor on $W$ satisfying (A) or (B).
Proposition~\ref{graph} contradicts HAP of $X$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The first assertion of Theorem~\ref{mixed} gives $X_\U/X\prec X$.
Theorem~\ref{tail} gives HAP of $X_\U/X$,
hence AP of this quotient. Theorem~\ref{mixed} now gives HAP of
$X_\U$. For the general assertion choose an ultrafilter on the
finite-dimensional subspaces $E\subset Y$ containing every tail
under inclusion. Choose maps $T_E:E\to X$ with
$C^{-1}\|y\|\le\|T_Ey\|\le\|y\|$. Send $y$ to the class of
$(T_Ey)_E$, assigning zero when $y\notin E$. Each finite linear
relation holds on a tail, so this is a linear embedding with
distortion at most $C$. Conversely every finite-dimensional subspace
of $X_\U$ embeds almost isometrically in $X$ by taking representatives
of a basis. Indeed the coordinate maps are uniformly bounded, and
their norms on individual unit vectors tend along $\U$ to one.
A finite net gives uniform convergence on the unit sphere.
\end{proof}

\begin{cor}
If $X$ has HAP, then $X^{(2k)}$ has HAP and $X^{(2k+1)}$ has AP
for every $k\ge0$.
\end{cor}
\begin{proof}
Apply local reflexivity and Theorem~\ref{main} successively to the
even duals. AP descends from a dual to its predual \cite{G}.
\end{proof}

\begin{rem}
The assertion fails for ultraproducts with varying factors. In a
separable space $D$ without AP \cite{E}, take increasing
finite-dimensional $D_n$ with dense union. Each has HAP, but for any
free ultrafilter on $\mathbb N$, $\prod_\U D_n$ contains $D$
isometrically via $x\mapsto[(x_n)]$ where $x_n\in D_n$ and $x_n\to x$.
\end{rem}

\section{Uniform approximation on subspaces}\label{sec:uniform}
The bounded approximation property (BAP) requires a common bound for
the norms of the approximants in the definition of AP. Bound one gives
the metric approximation property (MAP). The uniform approximation
property (UAP) requires $C<\infty$ and $r:\mathbb N\to\mathbb N$
such that for each $n$-dimensional $E\subset X$ some $A\in\mathcal L(X)$
satisfies
\[
             A|_E=\id_E,\quad\|A\|\le C,\quad\rank A\le r(n).
\]
The prefix H imposes the property on every subspace, with data allowed
to depend on the subspace. We will also use \emph{joint} UAP,
where $C$ and $r$ work for every space in a given family.

For a family $(E_i)$, $\prod_\U E_i$ denotes its Banach space
ultraproduct with the same boundedness and nullity conventions as
for ultrapowers. We give the finite-dimensional lifting argument
used in the ultrapower criterion of Heinrich \cite{H} because we
also need its uniform version for varying subspaces.

\begin{lem}\label{lift}
Let $Z=\prod_\U E_i$, $\dim F<\infty$ and $T\in\mathcal L(Z,F)$.
Given $z_j=[(z_{ij})]\in Z$ for $1\le j\le m$ and $\eta>0$,
on a set in $\U$ there are $T_i\in\mathcal L(E_i,F)$ of norm at most $\|T\|$
with $\max_j\|T_i z_{ij}-Tz_j\|<\eta$.
\end{lem}
\begin{proof}
The case $F=0$ is immediate. For $g_j\in F^*$ we first prove
\[
 \n{\sum_j z_j\otimes g_j}_{Z\pt F^*}
    =\lim_\U\n{\sum_j z_{ij}\otimes g_j}_{E_i\pt F^*}.
\]
Indeed any finite representation on the left lifts with error tending
to zero in each coordinate of a basis of $F^*$, hence in projective
norm. Conversely, let $L$ be the right side. Take representations
within $d>0$ of the coordinate norms. Normalize second factors, replace
them by points of a fixed finite $d$-net on the unit sphere and group
equal second factors. The sums of the first factors in each group
are bounded and give a tensor of cost at most $L+d$ in $Z\pt F^*$.
The error has each coordinate in an Auerbach basis bounded by
$d(L+d)$, so has norm at most $(\dim F)d(L+d)$. Let $d\downarrow0$.

If the conclusion fails, separate the desired tuple from the tuples
$(Bz_{ij})_j$, $\|B\|\le\|T\|$, on a set in $\U$ by functionals
$g_{ij}\in F^*$ with $\sum_j\|g_{ij}\|=1$ and gap at least $\eta/2$
in the maximum norm. By projective duality this means
\[
  \operatorname{Re}\sum_j g_{ij}(Tz_j)
    \ge\|T\|\,\n{\sum_j z_{ij}\otimes g_{ij}}_\pi+\eta/2 .
\]
Pass to norm ultralimits $g_j$ and apply the
identity above, using
$\|\sum_j z_{ij}\otimes(g_{ij}-g_j)\|_\pi
\le\sum_j\|z_{ij}\|\|g_{ij}-g_j\|\to_\U0$. This gives
$\operatorname{Re}\sum_j g_j(Tz_j)\ge
\|T\|\|\sum_j z_j\otimes g_j\|_\pi+\eta/2$, a contradiction.
\end{proof}

\begin{prop}\label{joint}
Fix a free ultrafilter $\U$ on $\mathbb N$. Let $\mathcal C$ be a
family of spaces and $\lambda\ge1$. Suppose that for every sequence
$W_i\in\mathcal C$ the ultraproduct $\prod_\U W_i$ has $\lambda$-BAP.
For every $\delta>0$ the spaces in $\mathcal C$ have joint UAP with
norm bound $\lambda+\delta$.
\end{prop}
\begin{proof}
Suppose this fails for some $\delta>0$ and some dimension $n\ge1$.
Choose $W_i\in\mathcal C$ and $n$-dimensional $E_i\subset W_i$
defeating the bound $\lambda+\delta$ at rank $i$. Choose Auerbach
bases $(x_{ij})_{j=1}^n$ of $E_i$ with coordinate functionals extended
to $f_{ij}\in S_{W_i^*}$ by Hahn--Banach.
Set $Z=\prod_\U W_i$, $x_j=[(x_{ij})_i]$, and $\eta=\delta/(8n)$.
Choose finite-rank $T:Z\to Z$ with $\|T\|\le\lambda$ and
$\|Tx_j-x_j\|<\eta$. Let $F=\ran T$. Taking representatives
of a basis of $F$ gives $v_i:F\to W_i$ representing the inclusion.
As in the proof of Theorem~\ref{main}, on a set in $\U$ we have
\[
 \|v_i\|\le\min(2,1+\delta/(2\lambda)),\qquad
                   \max_j\|v_iTx_j-x_{ij}\|<2\eta .
\]
On a further set in $\U$, Lemma~\ref{lift} gives $T_i:W_i\to F$
of norm at most $\lambda$ with $\max_j\|T_ix_{ij}-Tx_j\|<\eta$.
Then $B_i=v_iT_i$ has norm at most $\lambda+\delta/2$, rank at
most $\dim F$ and errors less than $4\eta$ on the basis. The maps
\[
       A_i x=B_i x+\sum_{j=1}^n f_{ij}(x)(x_{ij}-B_i x_{ij})
\]
fix $E_i$ pointwise, have norm at most $\lambda+\delta/2+4n\eta
=\lambda+\delta$ and rank at most $\dim F+n$. This contradicts the
choice of $E_i$ since $\U$ contains $\{i:i\ge\dim F+n\}$.
\end{proof}

\begin{cor}\label{super}
If $X$ is superreflexive and has HAP, all its subspaces have joint
UAP with norm bound $1+\delta$ for every $\delta>0$. In particular
$X$ has HUAP.
\end{cor}
\begin{proof}
For $W_i\subset X$, $\prod_\U W_i$ embeds isometrically into $X_\U$.
The latter is reflexive by superreflexivity and has HAP by
Theorem~\ref{main}. Thus $\prod_\U W_i$ is reflexive and has AP,
hence MAP by Grothendieck \cite{G}. Apply Proposition~\ref{joint}
with $\lambda=1$.
\end{proof}

\subsection{The remaining boundedness question}
We need the following separable reduction only for this subsection.
\begin{lem}\label{sepideal}
Every separable subset of a Banach space $D$ lies in a separable
subspace $V$ for which restriction $r:D^*\to V^*$ has a linear
right inverse $j$ of norm at most two. Given a separable subspace
$L\subset D^*$ we may arrange $jr|_L=\id_L$.
\end{lem}
\begin{proof}
Start with a countable dense subset of the prescribed set and fix
a dense sequence in $L$. At each of countably many stages take the
rational linear span and adjoin one solution of each solvable finite
system of strict inequalities of the forms
\[
 \n{\sum a_i v_i+\sum b_j z_j}<c,\qquad |h(z_j)-a|<b,
\]
where $v_i$ have already been selected, $h$ belongs to the sequence,
$z_j$ are unknowns in $D$ and the scalar data are rational
(complex rational when appropriate). Let $V$ be the closed span.

For finite-dimensional $E\subset D$ and $m\ge1$ this gives
$A_{E,m}:E\to V$ fixing $E\cap V$, of norm at most two, with
$|h(A_{E,m}x-x)|\le\|x\|/m$ for the first $m$ tests.
Indeed extend a basis of $E\cap V$ to one of $E$ and take a finite
$1/8$-net of the unit sphere with rational coordinates and norms
less than $9/8$. Replace the fixed basis vectors by selected vectors
so close that every net combination changes by less than $1/8$.
The inequalities with bound $5/4$ are solvable by the original
remaining basis vectors. Include small rational neighborhoods of
their test values, using continuity of the coordinate functionals.
Restore the fixed basis vectors after choosing a solution in $V$.
The norm bound is $(11/8)/(1-1/8)<2$.
Along an ultrafilter containing the tails of the pairs $(E,m)$
ordered by inclusion and magnitude, put
$(jg)(x)=\lim g(A_{E,m}x)$ on the tail where $x\in E$.
The two identities follow by construction.
\end{proof}

\begin{prop}\label{bap}
Over a fixed scalar field the following five assertions are equivalent.
\begin{enumerate}
\item Every HAP space has HUAP.
\item Every HAP space has BAP.
\item Every separable HAP space $Y$ with $R(Y)$ hereditarily BAP has BAP.
\item Every separable $Y$ with $Y^{**}$ having HAP and $R(Y)$
hereditarily BAP has BAP.
\item If $E$ is separable and $E^*$ has HAP, then $E^*$ has BAP.
\end{enumerate}
\end{prop}
\begin{proof}
Clearly $1\Rightarrow2\Rightarrow3\Rightarrow4$, $2\Rightarrow5$,
and $4\Rightarrow3$ by the even dual consequence.
For $5\Rightarrow4$ use Lemma~\ref{sepideal} with $D=Y^*$,
$L=J_YY$ and a countable norming set for $Y$. Denote the resulting
space by $E$. Then $\iota=rJ_Y:Y\to E^*$ satisfies $j\iota=J_Y$.
Since $E^*$ embeds into $Y^{**}$ it has HAP, hence BAP by 5.
For uniformly bounded finite-rank approximants $A$ on $E^*$,
$jA\iota$ approximates $J_Y$. Apply local reflexivity on its range
plus the span of a prescribed finite list from $J_YY$, fixing that
list with norm at most two. The errors on the list grow by at most
a factor of two. Uniformly bounded approximation on finite lists
gives BAP by taking finite nets of compact sets.

For $3\Rightarrow2$ recall that BAP of all separable subspaces of
$D$ implies hereditary BAP of $D$. Indeed, if $D$ lacks BAP, choose
for each integer $m$ a finite list and tolerance defeating every
finite-rank approximant of norm at most $m$. Put all lists in one
separable subspace $V$ as in Lemma~\ref{sepideal}. Any finite-rank
$A$ on $V$ extends by $A^{**}j^*J_D$ with norm at most $2\|A\|$
and range in $J_V(\ran A)$. Indeed $j^*J_D v=J_Vv$ for $v\in V$.
The BAP of $V$ therefore contradicts one of the chosen lists as
soon as $m$ exceeds twice its approximation bound. Apply the argument
also to each subspace of $D$.

Now all $R^j(X)$ have HAP by Lemma~\ref{local} and Theorem~\ref{main}.
Start at the zero space supplied by Lemma~\ref{height}. If $R^{j+1}(X)$
has hereditary BAP, then $R(W)$ has hereditary BAP for every separable
$W\subset R^j(X)$ by Lemma~\ref{local}. Assertion 3 and the preceding
paragraph give hereditary BAP at level $j$.
Finally assume 2 and let $W\subset X$ with $X$ having HAP.
For one fixed free ultrafilter on $\mathbb N$, the space $W_\U$
has HAP by Theorem~\ref{main}, hence BAP by 2. Proposition~\ref{joint}
applied to the singleton family $\{W\}$ gives UAP of $W$.
This proves $2\Rightarrow1$.
\end{proof}

\section{Finite tests and the remaining norm bound}
For a bounded nonnegative sequence $a=(a_k)$, write $P_X(a)$ if
for each $\varepsilon>0$ there are $C,r<\infty$ such that every
finite-dimensional $E\subset X$ and every sequence $x_k\in E$
with $\|x_k\|\le a_k$ admit $A\in\mathcal L(E)$ satisfying
\[
    \rank A\le r,\qquad \|A\|\le C,\qquad
                   \sup_k\|Ax_k-x_k\|\le\varepsilon .
\]

\begin{prop}
$X$ has HAP exactly when $P_X(a)$ holds for every null sequence $a\ge0$.
A common $C$ for all finitely supported $0\le a_k\le1$ and all
$\varepsilon>0$ is equivalent to joint UAP of the finite-dimensional
subspaces of $X$, and implies HUAP of $X$.
\end{prop}
\begin{proof}
If $P_X(a)$ fails for a null sequence, take counterexamples
$E_i,(x_{ik})$ to $C=r=i$ at a fixed tolerance $\varepsilon$.
For a free ultrafilter on $\mathbb N$, $Z=\prod_\U E_i\subset X_\U$
has AP if $X$ has HAP. The $z_k=[(x_{ik})]$ form a null sequence.
Choose finite-rank $T$ on $Z$ with $\sup_k\|Tz_k-z_k\|<\varepsilon/4$.
Set $F=\ran T$. Choose $m$ so $(1+2\|T\|)a_k<\varepsilon$ for $k>m$.
Represent a basis of $F$ to obtain $v_i:F\to E_i$ realizing the
inclusion, with $\|v_i\|\le2$ and $\|v_iTz_k-x_{ik}\|<\varepsilon/2$
for $k\le m$ on a set in $\U$. Apply Lemma~\ref{lift} with
$\eta=\varepsilon/8$. The maps $v_iT_i$ contradict the choice for
large $i$.

Conversely, given a null sequence $(x_k)$ in $W\subset X$, apply
$P_X((\|x_k\|))$ at tolerance $\varepsilon/3$ in each finite-dimensional
$E\subset W$, replacing points outside $E$ by zero. The resulting
$A_E$ have common bounds $C,r$. Along an ultrafilter containing the
tails take $Bx=\ws\text{-}\lim_E J_W A_E x$ where $x\in E$.
Then $\|B\|\le C$, $\rank B\le r$ by vanishing of evaluation
determinants of order $r+1$, and $\|Bx_k-J_W x_k\|\le\varepsilon/3$.
Local reflexivity on the range plus a sufficiently long initial
segment, fixing that segment with norm at most two, gives the required
approximation. On the tail use $(2C+1)\|x_k\|<\varepsilon$.
This suffices since every compact set lies in the closed absolutely
convex hull of a null sequence. Indeed, take finite $4^{-j}$-nets,
approximate each point successively starting at zero and multiply
the successive differences by $2^j$. The possible differences at
each level form a finite set and the coefficients $2^{-j}$ sum to one.

For the common bound take $a_k=\mathbf1_{\{1,\ldots,n\}}(k)$
and $\varepsilon=1/n$, so the resulting rank bound $r_n$ depends only
on $n$. Apply the assertion to an Auerbach basis $(x_j)_{j=1}^n$
of a subspace of $E$, padded by zeros. Extend the coordinate functionals
$g_j$ to $E$ without increasing their norms. Then
\[
  Bx=Ax+\sum_{j=1}^n g_j(x)(x_j-Ax_j),\qquad
  Bx_j=x_j,\quad \|B\|\le C+1,\quad \rank B\le r_n+n .
\] The reverse implication
follows by fixing the span of a finite list. For arbitrary $W\subset X$
take the same weak star limit over $E$ containing the subspace to be
fixed, then apply local reflexivity fixing that subspace.
\end{proof}

\begin{prop}\label{obstruction}
Put $\alpha(t)=\sup\{|t(J_YA)|:\rank A<\infty,\ \|A\|\le1\}$.
Then $Y$ fails BAP exactly when there are algebraic tensors
$t_n\in Y^*\otimes Y$ with
\[
           \tr t_n=1,\qquad \|t_n\|_\pi\to1,\qquad \alpha(t_n)\to0 .
\]
If $Y$ has HAP, no subsequence admits representations
$t_n=\sum_k f_{nk}\otimes y_{nk}$ with uniformly bounded total costs
and $\lim_{m\to\infty}\sup_n\sum_{k>m}\|f_{nk}\|\|y_{nk}\|=0$.
\end{prop}
\begin{proof}
Suppose BAP fails. In $\E$ let $K_\lambda$ be the weak star closure
of the $J_YA$ with $\rank A<\infty$, $\|A\|\le\lambda$.
Then $\dist(J_Y,K_\lambda)=1$. Indeed any $B\in K_\lambda$ with
$\|J_Y-B\|<1$ has an inverse $D$ in the algebra of Section~\ref{algebra}.
Postcomposition by $D^\sharp$ is weak star continuous and carries
$B$ to $J_Y$. This approximates $J_Y$ weak star by finite-rank maps
of norm at most $\lambda\|D\|$. Local reflexivity preserving any
finite list of test functionals gives weak operator approximation
in $Y$ with bound $2\lambda\|D\|$. Convex combinations give BAP.
The opposite distance inequality follows from $0\in K_\lambda$.

For $0<\theta<1$ separate $J_Y$ from the weak star compact convex
set $K_\lambda+\theta B_\E$. Normalizing the separating tensor yields
$\tr t=1$ and $\lambda\alpha(t)+\theta\|t\|_\pi<1$.
By strictness we may approximate in projective norm and renormalize
to obtain algebraic tensors. Let $\theta\uparrow1$, $\lambda\to\infty$
and use $\|t\|_\pi\ge1$. Conversely $\lambda$-BAP implies
$|\tr t|\le\lambda\alpha(t)$ by testing on the finitely many outputs.

For the last assertion rescale each pair to have equal factor norms.
Along a free ultrafilter form $u_k=[(y_{nk})_n]$ and
$g_k([(x_n)])=\lim_\U f_{nk}(x_n)$. Uniform tail control permits
termwise passage to the limit. Thus $\sum_k g_k\otimes u_k$ has
trace one, but represents $[(x_n)]\mapsto[(\widehat t_n x_n)]$,
which vanishes since rank-one tests give $\|\widehat t_n\|\le\alpha(t_n)$.
This contradicts Theorem~\ref{main}.
\end{proof}

The remaining issue in \cite[Section 5, Question 1]{JS} is whether
HAP alone implies HUAP. Proposition~\ref{bap} reduces the global
question to BAP for separable HAP spaces with hereditarily BAP
bidual quotient. Proposition~\ref{obstruction} rules out witnesses
with uniformly small tails. It gives no such tail bound for arbitrary
witnesses. The general implication remains unresolved here.

\section*{Acknowledgment}
GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to
providing the prompts. The author contributed no original mathematical
work or text. This manuscript was completed after an extended discussion.

\end{document}